\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,graphicx,booktabs,fancyhdr,microtype,xcolor}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Six candidate families for cubic drift cancellation under timing uncertainty},pdfauthor={Atsuo Sadahiro},pdfkeywords={experimental design, cubic drift, timing uncertainty, minimax variance, equidistribution}}
\definecolor{ink}{HTML}{184D63}
\newtheorem{theorem}{Theorem}
\newcommand{\sect}[1]{\section[#1]{\color{ink}#1}}
\newcommand{\V}{V_*}
\newcommand{\xx}{x_*}

\begin{document}
{\color{ink}\LARGE\bfseries Six candidate families for cubic drift\\[4pt] cancellation under timing uncertainty\par}
\medskip
{\large Atsuo Sadahiro}\quad ORCID 0009-0007-0245-0426
\begin{abstract}
Three measurement sites share an unknown cubic drift. We choose nine visits before the timing errors are known and recompute positive averaging weights after observing the times. The criterion is the largest conditional variance of a site average, maximized over timing errors. We show that eight visits cannot suffice. For a specified spacing and error budget, a computer-assisted argument gives a continuous optimum of $0.520424973522969\ldots$ in units of the single-observation variance. On a grid of step $1/n$, six families cover every optimal five-time shape for all $n\ge6$. The threshold is sharp. For $n\ge500$ the same list covers all plans within $0.0003/n$ of the optimum. Each family uniquely minimizes the five-time score up to reflection on a set of resolutions of positive natural density, and asymmetric shapes are required with density $0.2190472\ldots$. A quadratic approximation to the optimal value has error at most $3/n^3$, yet at $n=75$ it selects a suboptimal family. We also determine the limiting distribution of the scaled variance loss.
\end{abstract}
\sect{The measurement problem}
Let $g_i\in\{L,C,R\}$ label visits $i=0,\ldots,8$ and let
\[
 Y_i=\mu_{g_i}+P(t_i)+\epsilon_i,\qquad t_i=s_i+\delta_i,\quad
 |\delta_i|<h=3/20,\qquad \deg P\le3.
\]
Conditional on the times, the errors have mean zero and covariance $\sigma^2 I$. Fix $s_0=0,s_8=8$ and require actual gaps of at least $1/2$ for every perturbation. Equivalently $s_{i+1}-s_i\ge4/5$. Endpoints also experience timing error.

For each realization choose weights $w_i>0$ such that
$\sum_{g_i=g} w_i t_i^j$ is the same for all three sites for $j=0,1,2,3$, with the zeroth moment one. Site averages then share the same drift term, which cancels from every contrast. Write
\[
 D(g,s)=\sup_{\delta}\ \inf_{w}\ \max_g\sum_{i:g_i=g}w_i^2,\qquad
 V_n=\min_{g,\,s_i\in n^{-1}\mathbb Z}D(g,s).
\]
An empty weight set costs infinity. Denote the continuous infimum by $\V$. The loss measures site precision. For example, the conditional variance of a pairwise difference is the sum of two site variances.

The distinction between planning and estimation is essential. A single perturbed visit changes exactly one site's first moment if its positive weight is held fixed. Thus even first-order balance throughout an open timing box requires weights that respond to the realized times.
\newpage
\sect{Balance and the minimum number of visits}
Swanson and Schlamminger \cite{ab} study post-acquisition correction of polynomial drift in alternating two-configuration measurements and quantify its cost in precision. Atkinson and Donev \cite{ad} construct exact designs protected against linear and quadratic trends. Here the acquisition order, the planned times and the rule for choosing weights all enter the optimization. The timing errors can act jointly against the chosen schedule.

\textbf{Relation to nuisance-resistant designs.} The balance condition has a direct precedent in Rosa and Harman \cite[eq.~(6)]{rh}. For fixed realized times let $h_0(t)=(t,t^2,t^3)$ and assign mass $\xi(g_i,t_i)=w_i/3$ to each visit. Each treatment total is $1/3$. Therefore
\[
 \frac{\sum_{i:g_i=g}\xi(g_i,t_i)h_0(t_i)}
      {\sum_{i:g_i=g}\xi(g_i,t_i)}
 =\sum_{i:g_i=g}w_i h_0(t_i).
\]
Equal normalized averages of nuisance regressors are precisely the three moment constraints. In this representation the masses encode coefficients applied to nine individual observations. Interpreting them as proportions of replicated trials would change the variance calculation.

\textbf{Relation to convex intersection.} The common moment vector lies in the intersection of three convex hulls on the moment curve. At nine points in dimension three the ordinary Tverberg theorem \cite{tv} guarantees an intersecting partition. Here the partition must be fixed before observing the perturbations and every observation must receive positive weight. Perles and Sigron \cite{ps} study strong general position and alternating partitions on the moment curve. Strong general position already explains the obstruction below nine nodes. We include a direct proof to specify the quantifiers. The optimization contribution concerns one fixed word, a prescribed error radius and the variance cost of enforcing positive balance on a grid.

\textbf{Proposition.} Suppose the times can vary independently in nonempty open intervals preserving their order. If three sites admit positive normalized weights matching moments through degree three for every realization, there must be at least nine visits.

\begin{proof}
Any pair needs at least five visits. Otherwise subtract its two normalized measures. The signed difference annihilates degrees zero through three and has at most four distinct nodes. Invertibility of the square Vandermonde matrix using the first as many powers as nodes forces every coefficient to vanish.

For sorted counts $a\le b\le c$, the inequalities $a+b\ge5$ and $a+b+c\le8$ force $(a,b,c)=(2,3,3)$. Fix all five times at the first two sites. Their four moment equations have a one-dimensional kernel. Normalization fixes the scale, so the common functional on polynomials of degree at most three is fixed.

At the third site keep two times $u,v$ fixed and change the third from $z$ to $z'\ne z$. Subtract the two representations of the fixed functional. The difference is supported on $u,v,z,z'$ and vanishes on degrees zero through three. The four-node Vandermonde matrix forces the coefficient at $z$ to vanish, contradicting positivity.
\end{proof}

The following construction proves sufficiency under the stated timing budget. The grid theorem then identifies the five times that govern the precision loss.
\newpage
\sect{The continuous benchmark}
\begin{theorem}\label{cont}
Up to site names the optimal order is $LCRLCLRCL$. One optimal schedule is
\[
 (0,0.8,4-\xx,3,4,5,4+\xx,7.2,8),
 \qquad \xx=2.0300865227746216\ldots .
\]
The five $C,R$ times are forced. The inner $L$ times can each vary by $10^{-5}$ about the displayed values. The optimum is $\V=0.52042497352296937\ldots$.
\end{theorem}
\textbf{Reduction.} Restrict a word to any two sites. If it switches at most three times, put a simple root between successive runs at each switch. A polynomial of degree at most three now has opposite strict signs on the two sites, contradicting moment equality. Enumerating words in order of first occurrence leaves 47 (see the independent check). Section~\ref{cert} describes the exclusion of 46 words.

For the remaining word write $a<b<c<d<e$ for the realized times at $C,R,C,R,C$. The signed weights annihilate degrees zero through three. The four-row Vandermonde matrix has a one-dimensional kernel with entries proportional to $1/\prod_{j\ne i}(t_i-t_j)$ by polynomial interpolation. Alternating signs give positive weights $(r,1)/(1+r)$ at $R$ and $(u,1,v)/(1+u+v)$ at $C$, where
\begin{align*}
 r&=\frac{(d-a)(d-c)(e-d)}{(b-a)(c-b)(e-b)},\\
 u&=\frac{(c-b)(d-c)(e-c)}{(b-a)(d-a)(e-a)},&
 v&=\frac{(c-a)(c-b)(d-c)}{(e-a)(e-b)(e-d)} .
\end{align*}
Write $J=(1+r^2)/(1+r)^2$ and $I=(1+u^2+v^2)/(1+u+v)^2$ as functions of the five times. Both give lower bounds independently of $L$.

\textbf{Balancing the two sites.} Set $H=16/5$ and define
\[
 p(a,c,e)=\tfrac13\left(S+\sqrt{S^2-3(ac+ae+ce)}\right),\qquad S=a+c+e.
\]
With $a_0=-H+h,c_0=-h,e_0=H+h$ and $d_*=p(a_0,c_0,e_0)$, define $\xx$ by
\[
 J(a_0,-x-h,c_0,d_*,e_0)=I(-H-h,-x+h,h,x-h,H+h). \tag{1}
\]
On $[2.03008,2.03009]$ the difference changes from negative to positive. On the left $r>1$ and $(H-x)x(H+x+2h)$ decreases. On the right $u,v$ are fixed positive multiples of $( (x-h)^2-h^2)/((H+h)^2-(x-h)^2)$ and lie below one. Increasing this factor decreases $I$ since $u^2+v^2<u+v$. Hence the root is unique there. The common value defines the claimed bound.

The adversary can approach the faces of the open box by continuity. For $r$, increasing $a,e$ and decreasing $c$ helps. The denominator as a function of $b$ is log-concave, so its minimum is at an endpoint, here $-x-h$. The numerator peaks at $d_*$, strictly inside the allowed interval. Reflection handles $1/r$. Restricting all five errors to endpoints would miss this maximum.
\newpage
\sect{The grid theorem and how to use it}
Measure the five planned times relative to the midpoint of the outer $C$ visits, writing them as $(-A,X-D,X+Y,X+D,A)$. Put $p_*=(H,\xx,0,0)$. Define four smooth functions $f_i$ near $p_*$ by taking each of the following expressions at $(X,Y)$ and $(-X,-Y)$:
\begin{align*}
 f_R&=J(a,X-D-h,c,p(a,c,e),e),\quad (a,c,e)=(-A+h,X+Y-h,A+h),\\
 f_C&=I(-A-h,X-D+h,X+Y+h,X+D-h,A+h).
\end{align*}
In coordinates $(H-A,D-\xx,X,Y)$ denote their unreflected gradients at the optimum by $(a,b,p_1,q_1)$ and $(c,-d,p_2,q_2)$, respectively. Here $a,b,c,d$ denote coefficients only. Set
\[
 \beta=(a-c)/(b+d)=0.6002732119169124\ldots,\quad
 k=\lceil4n/5\rceil,\quad \rho=k-4n/5,\quad T+\theta=n\xx-\beta\rho,
\]
where $T$ is integral and $0\le\theta<1$. All floors use the defining expressions.
\begin{theorem}\label{six}
For every integer $n\ge6$ the optimal word is as in Theorem~\ref{cont}. Up to reflection, every optimal five-time shape satisfies
\[
 (2nA,2nD,2nX,2nY)=(8n-2k-j,2T+m,U,W)
\]
for a row of Table~\ref{tab}. At $n=5$ no row attains the optimum. For $n\ge500$ all six rows admit the construction below and the exact value is $\min_{\rm rows}\max_i f_i(A,D,X,Y)$.
\end{theorem}
\begin{table}[h]
\centering
\begin{tabular}{crrrrcr}
\toprule
Row &$j$&$m$&$U$&$W$&First-order phase interval& Wins, $6\le n\le500$\\\midrule
1&0&0&0&0&0 to 0.09681226&49\\
2&4&$-2$&0&0&0.09681226 to 0.20846688&56\\
3&3&$-1$&2&$-3$&0.20846688 to 0.31799049&46\\
4&2&0&0&0&0.31799049 to 0.60819367&152\\
5&1&1&2&$-3$&0.60819367 to 0.71771728&43\\
6&0&2&0&0&0.71771728 to 1&149\\\bottomrule
\end{tabular}
\caption{Phase endpoints are rounded. They select the linear approximation only.}\label{tab}
\end{table}

\textbf{Construction.} Use the supplied grid table below 500. Otherwise compare the four values for each row and take a minimizing row. In ticks, place $L$ at $0,3n,5n,8n$ and the middle $C$ at $4n$. The outer $C$ times and the two $R$ times are
\[
 k+(j-U-W)/2,\quad 8n-k-(j+U+W)/2;\qquad
 4n-W/2\ \pm (T+m/2).
\]
Divide by $n$. Near a tie one should increase arithmetic precision or retain both candidates. The theorem leaves freedom in the inner $L$ times.
\newpage
\sect{From local slopes to a finite list}
Write $e=H-A$, $t=D-\xx$. The maximum of the four linear terms is
\[
 M=\max\{ae+bt+|p_1X+q_1Y|,\ ce-dt+|p_2X+q_2Y|\}.
\]
Here $b,d>0$, $w=a-b\beta=0.0148099996213\ldots>0$. The two rows of coefficients, to show their scales, are
\[
 \begin{pmatrix}
 .04251246& .04614976&-.14117293&-.09502317\\
 -.19852852&-.35540237&-.00374775& .02077770
 \end{pmatrix}.
\]
The last two columns are nonsingular. Averaging the two affine expressions in the ratio $d:b$ removes $t$. For $e\ge0$, this bounds $we$ and both absolute values, and substitution bounds $t$. In particular $\|(e,t,X,Y)\|_\infty\le380M$ by inversion (the coefficient bounds are checked in the supplement).

\textbf{Arithmetic of the shape.} The two end gaps consume at least $2k$ ticks. Consequently $j\ge0$, and integrality of successive differences gives $U\equiv j+m$ and $W\equiv m$ modulo two. Reflect to $U\ge0$ and, when $U=0$, to $W\ge0$. Put
\[
 y=(m+\beta j)/2,\quad P=|p_1U+q_1W|/2,\quad Q=|p_2U+q_2W|/2.
\]
Direct substitution gives $nM=w\rho+F(\theta)$, where
\[
 F(\theta)=\max(\ell-b\theta,r+d\theta),\quad
 \ell=wj/2+by+P,\qquad r=wj/2-dy+Q. \tag{2}
\]
The two rows with $j=U=W=0$ and $m=0,2$ give an envelope bounded by $B=bd/(b+d)$. A competitor must have
$wj/2+(dP+bQ)/(b+d)\le B$ and $-B/d\le y\le1+B/b$.
These imply $j\le5$, $P\le b$, $Q\le d$, $U\le21$, $|W|\le30$ and $-6\le m\le4$. Testing $\ell-b,r\le B$ and the weighted bound leaves 28 entries when both signs of $W$ are retained at $U=0$. Removing dominated intercept pairs leaves seven. One lies above the six-row envelope throughout. Comparing the remaining lines gives Table~\ref{tab}. Write $\Phi$ for their lower envelope.

\textbf{Why a first-order comparison needs a second step.} At a crossing, the leading terms tie. Even away from crossings, small linear differences need control of the nonlinear terms. For $n\ge500$ the certificate below proves
\[
 D(g,s)\ \ge\ \V+\min(0.00011,M/2),\qquad
 V_n<\V+0.05/n \tag{3}
\]
for the surviving word in the first inequality. Hence an optimizer satisfies $nM<0.1$. Applying the same inversion with this relaxed bound gives $0\le j\le13$, $-9\le m\le8$, $0\le U<55$, $|W|\le76$. Filtering by $\ell-b,r$ and the weighted bound, each at most $0.1$, leaves 520 rows. Section~\ref{nonlinear} excludes the extra 514 without assuming that the linear winner stays optimal.
\newpage
\sect{Computer-assisted proof of the benchmark}\label{cert}
The numerical lemmas below refer to the source bundle. A number in parentheses after a certificate heading identifies the corresponding directory under \texttt{src/}. Its scripts and stored output are part of the argument. Decimal thresholds in inequalities are rational.

\textbf{Word exclusion (58, 62).} Form the $8\times9$ matrix whose two blocks are differences of moment sums between two sites and a reference site, in degrees zero through three. The signed maximal minors give a kernel vector. Mixed strict signs rule out positive weights, and a nonzero common site sum permits normalization. Boundary witnesses are justified in Section~\ref{details}. For a box of slack variables $s_i-0.8i\in[l_i,u_i]$, one adversarial time in
$0.8i+[u_i-h,l_i+h]$ works simultaneously for every schedule in the box. Subdivide when the test is inconclusive, retaining nondecreasing slacks between 0 and 1.6. The integer tests in \texttt{prove.cpp} give a bound of 0.5312 for 44 words and 0.5241 on retry for 012010201 and 012101201. Digits label sites by first occurrence. For these two words at $n=5,6,12$ the coarse checks enumerate respectively $6435,6435,245157$ schedules per word, giving bounds $0.5312,0.525,0.525$. The counts are $\binom{8n-8k+7}{7}$ by distributing slack.

\textbf{Upper certificates (56).} On each realized time interval $[l,u]$ write the time as $l(1-z)+uz$. Expand every minor in products of $z^j(1-z)^{3-j}$, elevating degrees by powers of $(1-z)+z$. The basis is nonnegative. When the common site-sum coefficients are positive, normalized weights are convex combinations of the normalized coefficient vectors. Convexity bounds their squared norm by the largest coefficient score. For $C$, 1022 of $4^5$ scores are strictly below $\V$ and the other two are (1) and its reflection. For $L$ the full $4^9$ test uses radii 0.15001 around the displayed design with the $R$ times rounded to 1.96991 and 6.03009. It proves positive $L$ weights and a bound below 0.469003. The other weights are positive by interlacing. This also proves the stated freedom of the $L$ visits.

\textbf{Lower certificate (56).} Use $f_C$ and its reflection and replace the moving fourth argument of $f_R$ by $X+D+d_*-\xx$ before reflection. These four tests are admissible as limits throughout the feasible set. Form residuals by subtracting $r_*=r(t_R)$ from $r$ and $\V$ from $I$, clearing positive denominators. Here $t_R$ denotes the left tuple in (1) at $\xx$. Search
$[1.6,3.2]\times[.8,2.4]\times[0,1.6]\times[-1.6,1.6]$.
Necessary inequalities are $A-D-X\ge.8$, $D\pm Y\ge.8$. Gap, direct interval and centered gradient tests close 3934, 11345 and 20302 boxes. For the last 16, the averaged residual Jacobian along the segment from $p_*$ is invertible with strictly negative first inverse row. Nonpositive residuals imply $A-H\ge0$, with equality only if all vanish. Thus $A\le H$ forces $p_*$, completing Theorem~\ref{cont}.
\newpage
\sect{Certification on the grid}\label{large}
\textbf{Finite range.} For $6\le n\le500$ the search in \texttt{src/59/grid.py} starts with a symmetric trial bound. In units of $1/(2n)$ the first two coordinates lie in $[6k,8n-2k]$ and $[4k,8n-4k]$ since two inner gaps each span two visits. The remaining coordinates satisfy $0\le2nX\le3.2n$, $|2nY|\le3.2n$. Bisect integer boxes, discard impossible spacings and parity, and use four fixed perturbations at the trial threshold, directly or by the mean value bound
$F(m)+\nabla F(B)(B-m)$ for box $B$ with center $m$. For each surviving point compare all 32 corners for $C$ and both orientations of the clipped cubic maximum for $R$. This gives lower bounds. At the winning point the noncorner coefficient test for $C$ and enlarged boxes for $L$ prove attainability. Separate $L$ checks cover $11,12,18$. The comparison in \texttt{audit62.py} also checks the trial bound and the other words. At $n=5$ the attaining schedule is
$(0,5,11,15,20,25,31,36,40)/5$ with value $0.528842494\ldots$. Only row 2 could beat it by the two-site bound. All 20 completions of that shape fail positivity or exceed 0.5312 at a limiting realization (58).

\textbf{Uniform upper bound.} For $n\ge500$ each row has direction
$u=(-\rho-j/2,m/2-\beta\rho-\theta,U/2,W/2)$ from $p_*$ with step $\tau=1/n$. The grid construction respects the gaps. The $L$ certificate gives a bound below 0.509555. The stationary point for each $R$ orientation stays interior. For $C$ allow each relative planned time to move by 0.008. The derivative test in \texttt{cbound.py} discards 14432 boxes below $\V$ and 8223 by monotonicity. Four reduce to an edge where convexity in the middle time follows on 128 intervals. Thus the two stated corners suffice whenever $C$ can control the maximum. Theorem~\ref{cont} rules out a maximum below $\V$. On the first-order winning intervals, $w\rho+\Phi<0.0463$ and the absolute second directional derivative divided by two is below 1.7. This gives (3)'s upper bound.

\textbf{Localization.} The test at 0.520535 in \texttt{local62.py} leaves 164 boxes within distance 0.05. Within that neighborhood \texttt{box.cpp} uses a boxwise upper bound on $\min(.00011,M/2)$ as the excess to beat. The ratio threshold $(1+\sqrt{2v-1})/(1-\sqrt{2v-1})$ has derivative below 16 here. Centered tests exclude 1201094 and 501767 boxes via $R$ and $C$. The remaining 1389 boxes have radius from $p_*$ below $10^{-4}$. There the four smooth tests are admissible, and the quadratic remainder is bounded by $5\|p-p_*\|_\infty^2$ via interval second derivatives (61, \texttt{bound.py}). Since the norm is at most $380M$, the lower excess is at least $0.81M$. This proves (3).
\newpage
\sect{Nonlinear comparison and the value error}\label{nonlinear}
\textbf{Excluding the 514 rows.} On each linear winning interval let $G$ be the minimum difference between a competing function (2) and the selected one. Test the endpoints and the competitor's kink if inside. Between these points the difference is concave. For each competitor use the fixed $R$ displacement of Section~\ref{cert} and the $C$ corner, choosing the orientation with larger linear term in each case. Stationarity makes the fixed and moving $R$ derivatives agree at zero. If $z_i$ are unnormalized cofactor weights, $Q=(\sum z_i)^2$, and $a_0$ is the linear term, the normalized remainder is
\[
 \frac{\sum z_i^2-(\V+a_0\tau)Q}{\tau^2 Q}.
\]
The constant and linear coefficients cancel identically by (1) and stationarity. Let $D_0$ bound the degrees of $Q$ and $\sum z_i^2$. We take $D_0=6$ for $R$ and $D_0=12$ for $C$. The numerator must retain one additional degree. In particular its coefficient of $\tau^{D_0+1}$ is $-a_0[\tau^{D_0}]Q$. The code uses 14 series coefficients and evaluates the numerator after division by $\tau^2$ by Horner's rule, starting with this coefficient. A test gives a lower bound only if the interval for $Q$ is strictly positive. An upper remainder $H_0$ for the selected row follows from its second derivatives or from the quadratic coefficients plus $8/500$. With $L$ a common lower bound for both remainders, $500G+L>H_0$ suffices. Where needed, \texttt{proof.py} subdivides phase and residue ranges or compares a single test with the entire selected row. All 514 rows are excluded, proving Theorem~\ref{six}.

\begin{theorem}
Let $q_{ki}$ be the degree-two Taylor polynomial of $f_i(p_*+\tau u_k)$ at zero for row $k$, holding $\rho,\theta$ fixed. Then for $n\ge6$
\[
 \widehat V_n=\min_k\max_i q_{ki}(1/n),\qquad
 |V_n-\widehat V_n|\le 3/n^3.
\]
\end{theorem}
\begin{proof}
For $6\le n\le500$, \texttt{residual.py} gives $n^3|V_n-\widehat V_n|<0.14$. For $n\ge500$, write $g_{ki}(t)=f_i(p_*+tu_k)$. We prove the stronger rowwise bound
\[
 S_k=\max_i g_{ki}(1/n),\quad Q_k=\max_i q_{ki}(1/n),\qquad
 |S_k-Q_k|\le 3/n^3.
\]
For each of six rows and five residues, \texttt{remainder.py} starts with 32 phase intervals and the full step interval $[0,1/500]$. The cubic coefficient in the translated series $g_{ki}(t+s)$ encloses $g_{ki}'''(t)/6$ by ball arithmetic \cite{arb}. All four absolute enclosures must be below 3. Otherwise bisect, alternating phase and step. The 960 initial boxes yield 1939 leaves at depths zero through four, with counts $728,81,607,113,410$. Both children include the common endpoint. Taylor's theorem gives the uniform test error and finite maxima and minima preserve it.
\end{proof}

\textbf{Selection rule.} Let $j$ minimize $Q_j$. Discard $k$ only if $Q_k-Q_j>6/n^3$. Then $S_k\ge Q_k-3/n^3>Q_j+3/n^3\ge S_j$. Every exact minimizer survives. For $500\le n\le1000$, \texttt{selection.py} retains one row in all 501 cases, agreeing with direct comparison. The rule is restricted to $n\ge500$.

\textbf{A decision at 75 ticks per unit.} Row 3 wins the quadratic comparison. Its two-site lower bound exceeds the continuous value by 798.551443 parts per million, versus 798.481884 for the attained row 4. The optimal ticks are $(0,61,148,225,300,375,452,539,600)$. Accuracy of the value alone cannot justify choosing the row. No last exceptional grid is asserted.

\newpage
\sect{How often each shape is necessary}
Write $0=\tau_0<\tau_1<\cdots<\tau_6=1$ for the exact breakpoints of Table~\ref{tab}, numbered from left to right. In terms of (2), $\tau_i=(\ell_{i+1}-r_i)/(b+d)$ at each interior switch. Here the subscript on $r_i$ denotes the intercept of family $i$.

\begin{theorem}\label{frequency}
Within each residue class modulo five, the relative natural density of resolutions with row $i$ uniquely optimal up to reflection is $\tau_i-\tau_{i-1}$. Thus none of the six rows can be dropped even if arbitrarily many initial resolutions are ignored. The density requiring an asymmetric five-time shape is
\[
 (\tau_3-\tau_2)+(\tau_5-\tau_4)=0.2190472190131743\ldots .
\]
\end{theorem}
\begin{proof}
First $\xx$ is irrational. If it were rational, the right side of (1) would be rational. The radicand in $d_*$ equals $3081/100$, a nonsquare. The two roots of the derivative of $(t-a_0)(t-c_0)(e_0-t)$ lie in $(a_0,c_0)$ and $(c_0,e_0)$, respectively. The values there have opposite signs. Thus $K=r(t_R)>0$ and its quadratic conjugate $K'$ is negative, since the rational denominator is unchanged. Equality of the conjugate scores would imply $(K-K')(KK'-1)=0$ by cross multiplication, which is impossible. Here $t_R$ is the left tuple in (1).

Along $n=5m+s$ the phase is a rotation by $5\xx$ modulo one. For each nonzero integer frequency the normalized exponential sum tends to zero by the geometric sum formula. Trigonometric approximation, then continuous upper and lower approximations of interval indicators, give uniform distribution.

Uniformly in the six rows the exact score equals
$\V+(w\rho+F_i(\theta))/n+O(n^{-2})$
by the second derivative bounds. On a closed subinterval of $(\tau_{i-1},\tau_i)$ the linear score has a strictly positive advantage over each competitor. Thus row $i$ wins there for all sufficiently large $n$. Shrinking the deleted neighborhoods of the switches to zero proves the density assertion and gives zero density to ties. Exactly rows 3 and 5 have nonzero $(U,W)$.
\end{proof}
\begin{center}
\includegraphics[width=.94\linewidth]{phase.pdf}\\[-1pt]
\small Figure 1. The lower envelope in (2). Numbers identify rows. Shading marks rows 3 and 5. The short increasing segments just before the switches are included.
\end{center}
\newpage
\sect{Distribution of the loss across grid resolutions}
The randomness in this section comes from sampling a resolution. Timing errors are still chosen adversarially. Choose $n$ uniformly from $6,\ldots,N$ and put $L_n=n(V_n-\V)$.
\begin{theorem}
As $N\to\infty$, $L_n$ converges in distribution and in every fixed positive integer moment to
\[
 L=wS/5+\Phi(Z),
\]
where $S$ is uniform on $\{0,1,2,3,4\}$ and $Z$ is independently uniform on $[0,1]$. The law has a piecewise constant density. In particular,
\[
 \lim_{N\to\infty}\frac{1}{N-5}\sum_{n=6}^N n(V_n-\V)
 = 0.02407229284010363\ldots.
\]
\end{theorem}
\begin{proof}
Since $\rho=(n\bmod5)/5$, minimization of the uniform row expansions gives
$L_n=w\rho+\Phi(\theta_n)+O(1/n)$. For continuous test functions, uniform continuity on a bounded range removes the remainder in the average. The conditional uniform distribution in the preceding proof applies to each residue. The five classes have equal limiting weight. The range is bounded, so the same argument applies to every fixed power.

Split each winning interval at its interior kink, if present. There are ten resulting intervals $I$. On each, $\Phi$ has slope $m_I\in\{-b,d\}$, with both possible slopes nonzero. Changing variables on each interval gives the following density away from its finitely many endpoints:
\[
 f_L(z)=\frac15\sum_{s=0}^4\sum_I
 \frac{\mathbf 1\{z-ws/5\in \Phi(I)\}}{|m_I|}.
\]
No point has positive mass. If $y_I^-,y_I^+$ denote the two endpoint values in phase order, integration gives
\[
 \mathbb E L=\frac{2w}{5}+\sum_I |I|\,(y_I^-+y_I^+)/2.
\]
The sum after the plus sign is $0.01814829299158447\ldots$ by \texttt{phase.py}. The reported decimals are rounded. The affine formulas define the exact law.
\end{proof}

\textbf{Accumulated loss.} Writing $\mu=\mathbb E L$ and $A_k=\sum_{n=6}^k L_n=\mu k+o(k)$, partial summation gives
\[
 \sum_{n=6}^N(V_n-\V)=\frac{A_N}{N}+\sum_{k=6}^{N-1}\frac{A_k}{k(k+1)}
 =\mu\log N+o(\log N).
\]
Thus the same constant controls accumulation across consecutive resolutions.

\textbf{Interpretation.} Sampling only multiples of five removes the deterministic shift $wS/5$. It leaves the full phase-dependent component. For example, the fraction of asymmetric winners in the finite table is $89/495$, whereas Theorem~\ref{frequency} gives the limiting fraction separately for each residue class. The calculation does not assign probabilities to different timing errors or imply that the variance decreases with each refinement of the denominator.
\newpage
\sect{Details of the certificates}\label{details}
\textbf{How to reconstruct the weights.} Given the normalized $R$ weights, the four $L$ nodes $\lambda_1,\ldots,\lambda_4$ determine the remaining weights by interpolation. Put
\[
 P_j(t)=\prod_{i\ne j}\frac{t-\lambda_i}{\lambda_j-\lambda_i},
 \qquad w_{L,j}=\frac{rP_j(b)+P_j(d)}{1+r}.
\]
Applying the $R$ functional to the interpolation formula proves all moment equalities, including normalization. Positivity of these four numbers is a separate condition. This explains why the lowest two-site score can fail at $n=5$.

\textbf{Example with realized times.} Suppose the times equal the plan at $n=75$ in Section 8. In chronological order within each site the formula gives
\[
 w_L=\frac{(17479,66896,66896,17479)}{168750},\quad
 w_C=\frac{(11552,34017,11552)}{57121},\quad
 w_R=\frac{(1,1)}{2}.
\]
The largest variance factor is $1/2$ at $R$. Allowing timing errors raises the worst-case factor to $0.5208405234\ldots$. After a timing change the weights must be recomputed.

\textbf{A lower witness at the boundary.} Write $v(t)=(1,t,t^2,t^3)^\top$. Use columns $(v,0)$, $(0,v)$ and $(-v,-v)$ for the three sites in the eight-row moment matrix. If any maximal minor is nonzero, the signed minors span its kernel. With both signs present the required positive weights cannot exist, and the strict sign conflict persists in a neighborhood. With all nonzero entries of one sign, the common sum is nonzero by the zeroth equations. Normalizing gives the only possible solution. Along a sequence approaching a closed-box witness from the interior, either feasibility fails or the normalized vector converges to this vector. Thus the limiting score is a lower bound even for an open error box. If all minors vanish the test makes no rejection.

\textbf{Exact arithmetic in the word search.} For a deleted column expand the determinant in its first four rows. There are at most $\binom84$ products of two four-node Vandermonde determinants. At scale 120 the time range has length at most $8.3\cdot120=996$. Thus every partial sum is bounded by $70\cdot996^{12}<2^{127}-1$. The coarser tests use smaller scales. For a common shift $s\ge0$ write $a_i=\lfloor |v_i|/2^s\rfloor$ for the absolute cofactor magnitudes after shifting. The bound
\[
 \frac{\sum a_i^2}{(\sum (a_i+1))^2}
 \le\frac{\sum v_i^2}{(\sum |v_i|)^2}
\]
holds site by site. A floating-point screen can skip a test, but every rejection via this inequality is checked by integer cross multiplication. The code bounds $\sum(a_i+1)<2\cdot10^{14}$, so even multiplication by $10^6$ fits the signed accumulator.

\textbf{Why a coefficient bound controls all perturbations.} Let $B_\nu$ be products of $z^j(1-z)^{3-j}$ on the unit cube, $c_\nu$ the vectors of site coefficients, and $d_\nu=\mathbf1^\top c_\nu>0$. The normalized site vector is
\[
 \frac{\sum_\nu B_\nu c_\nu}{\sum_\nu B_\nu d_\nu}
 =\sum_\nu\frac{B_\nu d_\nu}{\sum_\mu B_\mu d_\mu}\,
 \frac{c_\nu}{d_\nu}.
\]
The coefficients on the right sum to one. The convex squared norm is bounded by the greatest coefficient score. Positivity follows separately from positive components, or from the interlacing formula for $C,R$.
\newpage
\sect{Checks on the computer-assisted argument}
\textbf{Strict comparison in the finite search.} At each resolution, the search starts from a two-site trial shape and prunes boxes only by necessary conditions or a lower bound exceeding its score. For an ordered list of surviving lower scores $b_1,\ldots,b_m$, the revised driver checks $b_1<b_j$ for every $j>1$ before choosing the upper certificate. It also requires $b_1$ strictly below the trial bound or the selected integer shape identical to the trial shape. The floor defining $T$ is verified by enclosing its fractional part strictly between zero and one on this finite range.

The seven resolutions below use a separate upper certificate. They undergo the same strict comparison as all other resolutions. The table gives conservative downward truncations of the separation from the next surviving lower score. A single survivor needs no pairwise comparison. These separations concern the retained list only.
\begin{center}
\begin{tabular}{rrr}
\toprule
$n$ & Surviving shapes & Separation greater than\\\midrule
6 & 1 & ---\\
11 & 5 & $1.73\cdot10^{-4}$\\
12 & 6 & $3.59\cdot10^{-4}$\\
18 & 6 & $2.46\cdot10^{-4}$\\
53 & 8 & $2.42\cdot10^{-6}$\\
59 & 7 & $1.58\cdot10^{-7}$\\
120 & 2 & $6.92\cdot10^{-7}$\\
\bottomrule
\end{tabular}
\end{center}
Of 495 searches, 188 have one survivor. The other 307 require strict comparisons. The smallest recorded separation among those 307 lists is $3.62005634\times10^{-8}$ at $n=75$, the sole quadratic misclassification in this range. All comparisons precede decimal conversion. The separate attainability checks, including the one at $n=500$, remain in force. The regenerated schedule and error tables are compared by SHA-256 with the archived tables.

\textbf{Localization cross-check.} The supplemental program \texttt{local\_ad.cpp} evaluates the two residuals directly from the five nodes. It propagates a center value, an interval value and four derivatives, using the product rule and $(u/v)'=(u'-(u/v)v')/v$. The boxwise threshold is held constant. Each basic operation expands the endpoints to adjacent binary64 values and the rounded constants receive a margin of $2\cdot10^{-14}$. It excludes 1,201,537 boxes via R and 502,466 via C. As in the original test, 1,389 reach the inner bound. Both implementations share the witnesses and subdivision rule.

\newpage
\sect{A tolerance for recovering the six families}\label{tolerance}
\begin{theorem}
For $n\ge500$, every admissible plan with
\[
 D(g,s)\le V_n+\frac{3}{10^4 n}
\]
has the order of Theorem~\ref{cont} up to relabeling, and its five-time shape is in Table~\ref{tab} up to reflection.
\end{theorem}
\begin{proof}
On the first-order winning intervals, Section~\ref{large} gives
$n(V_n-\V)<0.0463+1.7/500=0.0497$.
Thus $n(D(g,s)-\V)<0.05$. The other orders cost at least $0.5241$, so the order is forced. By (3), $nM<0.1$ since $0.00011n\ge0.055$. This leaves the same 520 rows as in Section 5. We give a second interval calculation for the remaining exclusion.

\textbf{Remainders without polynomial truncation.} Set $t=1/n$. Write $f=f_0+t f_1+t^2 E_f$ and $s_f=f_1+tE_f$. For an affine input take $E_f=0$. Add componentwise. For a product, quotient $v=f/g$ with $g>0$, and square root $u=\sqrt f$ with $f>0$, use
\[
\begin{aligned}
 E_{fg}&=f_0 E_g+g_0 E_f+s_f s_g,\\
 E_v&=(E_f-v_0 E_g-v_1 s_g)/g,\quad
 v_0=f_0/g_0,\quad v_1=(f_1-v_0g_1)/g_0,\\
 E_u&=(E_f-s_u^2)/(2u_0),\quad
 s_u=s_f/(u+u_0),\quad u_1=f_1/(2u_0).
\end{aligned}
\]
These identities follow by multiplication and extend to zero. Evaluate them on $0\le t\le1/500$ using the ratios of Section 3. For the competing row take the two fixed tests of Section~\ref{nonlinear} with respective remainder lower bounds $L_R,L_C$. For the selected row use a common upper bound $H_1$ for all four smooth tests, including the moving stationary point.

\textbf{Endpoint comparison.} On a phase interval $[l,h']$, write the competing and selected intercept pairs as $(p,q)$ and $(a',b')$. Set
$P=p+\min(0,(L_R-H_1)/500)$ and $Q=q+\min(0,(L_C-H_1)/500)$.
Subtracting the two selected lines separately cancels $w\rho$. The resulting maxima are respectively nondecreasing and nonincreasing in phase. Hence $n$ times the excess over the selected row is at least
\[
 \min\{\max(P-a',Q-a'+(b+d)l),\
         \max(Q-b',P-b'-(b+d)h')\}.
\]
The program \texttt{audit\_exclusions.py} tests all $514\cdot6$ pairs. It separates the five residues and bisects phase as needed. Every lower bound exceeds $0.0003$. The selected row is attainable, so this also bounds the excess over $V_n$ from below.
\end{proof}
\textbf{Using a computable threshold.} A certified upper bound on the cost of a plan can be compared with the quadratic prediction alone. By Theorem 3 the sufficient condition is
\[
 D(g,s)\le \widehat V_n+\frac{0.0003}{n}-\frac{3}{n^3}.
\]
For example, at $n=500$ this permits an excess of $5.76\cdot10^{-7}$ over the prediction. A bound on the exact plan cost is still required.

This tolerance concerns membership in the list. It gives no separation between two rows on the list or between completions of one shape.
\newpage
\sect{Reproducing the results}
In a clean copy of the supplement, use the following commands. The first three check the files and the two exclusion arguments. The last reproduces Section 11 with rational inputs.
\begin{verbatim}
sha256sum -c SHA256SUMS
sh replay.sh
sh tolerance.sh
python3 weights.py 0 61/75 148/75 3 4 5 452/75 539/75 8
\end{verbatim}
The driver isolates the finite search, the large-grid calculations and the continuous and small-grid certificates in separate directories. The second exclusion argument shares the candidate pool and the continuous benchmark with the first. Its bounds for each row and phase interval appear in \texttt{exclusions.csv}. The final comparisons include both finite tables, the selection and separation tables, the interval counts and the phase integrals. The file \texttt{phase.csv} lists the ten affine pieces in Figure 1. For a short check of the distribution alone, run \texttt{sh prepare.sh}, \texttt{python3 phase.py} and \texttt{python3 audit\_phase.py} in a fresh copy.

\texttt{audit\_weights.py} verifies positive weights and all moment identities in rational arithmetic at 6,598 realizations. For each of the 995 plans from $n=6$ through 1,000, it compares interpolation with a direct matrix solve at the plan and at one perturbation. For nine selected plans it also tests all $2^9$ sign choices at magnitude $0.149$. These tests check the implementation. The box certificates establish the uniform guarantees.

\small
\textbf{Scope and reproducibility.} The proof uses integer arithmetic, Arb enclosures and a padded binary64 interval routine compiled without contraction. It depends on the attached programs and the arithmetic environment. It has no formal verification. The error budget, conditional noise model and knowledge of actual times are essential assumptions.

\end{document}